\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The hat guessing numbers of K(4,4) and K(3,8)},pdfauthor={Shawn Pereira}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\HG}{\operatorname{HG}}
\newcommand{\rem}{\operatorname{rem}}
\newcommand{\repo}{\url{https://github.com/recurshawn/hat-guessing-k44}}

\title{The hat guessing numbers of $K_{4,4}$ and $K_{3,8}$}
\author{Shawn Pereira}
\date{December 2026}

\begin{document}
\begin{abstract}
The hat guessing number $\HG(G)$ of a graph $G$ is the largest number of colours $q$ for which players on the vertices of $G$, each seeing only the hats of their neighbours, have a guessing strategy that guarantees at least one correct guess. We show that $\HG(K_{4,4})=4$, settling the case $n=4$ of the conjecture of He, Ido and Przybocki that $\HG(K_{n,n})\le n$ for every $n\ge 3$. With five colours no strategy wins: a peeling argument and a counting argument over combinatorial boxes reduce this to finite checks, which are done by computer. With four colours we give an explicit winning strategy, found by a SAT search over strategies that are equivariant under translation of the colours by $\mathbb{F}_2^2$. Both halves are formalised in Lean~4. The winning strategy is checked by the Lean kernel alone, while the five-colour bound also relies on four \texttt{native\_decide} computations. We also show that $\HG(K_{3,8})=4$, so $\HG(K_{3,n})=4$ for every $n\ge8$; previously the least $n$ known to have this property was $27$. The proof reduces the four-colour game on $K_{3,n}$ to covering $3\times3\times3$ boxes in $[4]^3$ by classes of $n$ partitions, and gives eight partitions found by simulated annealing; this win is also checked in Lean~4. As checks, the same tools reproduce $\HG(K_{2,2})=\HG(K_{3,3})=3$. The value of $\HG(K_{3,n})$ for $4\le n\le7$ remains $3$ or $4$.
\end{abstract}
\maketitle

\section{Introduction}

In the hat guessing game on a graph $G$ with $q$ colours, an adversary places a hat of one of $q$ colours on each vertex. Each vertex sees the colours on its neighbours, but not its own, and then guesses its own colour. No communication is allowed once the hats are placed, but the vertices agree on a deterministic strategy in advance. The vertices win if at least one of them guesses correctly. The \emph{hat guessing number} $\HG(G)$ is the largest $q$ for which a winning strategy exists. This parameter was introduced by Butler, Hajiaghayi, Kleinberg and Leighton~\cite{BHKL}, and has since been studied for many classes of graphs; see for instance~\cite{ABST,HIP}.

For complete bipartite graphs, He, Ido and Przybocki~\cite{HIP} proposed the following conjecture (Conjecture~5.1 in the arXiv version, Conjecture~28 in the journal version).

\begin{conjecture}[He--Ido--Przybocki]\label{conj:HIP}
For every $n\ge 3$, $\HG(K_{n,n})\le n$.
\end{conjecture}

They proved the case $n=3$, namely $\HG(K_{3,3})=3$. Ran\dj{}elovi\'c~\cite{Ran} proved the conjecture for all sufficiently large $n$. In this note we settle the case $n=4$, with equality.

\begin{theorem}\label{thm:main}
$\HG(K_{4,4})=4$.
\end{theorem}

The proof is computer-assisted and has two halves.
\begin{itemize}
\item \emph{Upper bound} (Sections~\ref{sec:setup}--\ref{sec:data}): no strategy wins with $5$ colours. A peeling argument reduces this to a lower bound on the size of certain sets in $[5]^4$, which in turn reduces to finite checks over all configurations of five combinatorial boxes. The final inequality has little slack ($5\cdot 126=630>625$), so the result should be read, and checked, as a computer proof.
\item \emph{Lower bound} (Section~\ref{sec:win}): an explicit strategy wins with $4$ colours.
\end{itemize}
Both halves are formalised in Lean~4~\cite{Lean4} with Mathlib~\cite{Mathlib} (Section~\ref{sec:lean}).

In Section~\ref{sec:k3n} we turn to the unbalanced graphs $K_{3,n}$. Here $\HG(K_{3,n})$ is $3$ or $4$ for every $n\ge3$, and the construction of Gadouleau and Georgiou~\cite{GG} shows that $\HG(K_{3,27})=4$. We bring $27$ down to $8$.

\begin{theorem}\label{thm:k38}
$\HG(K_{3,8})=4$. Consequently $\HG(K_{3,n})=4$ for every $n\ge8$.
\end{theorem} To our knowledge, neither bound for $K_{4,4}$ had appeared before; searches of arXiv, the web and GitHub on 17 December 2026 found no earlier claim. Likewise we found no claim of a four-colour win on $K_{3,n}$ for any $n<27$ (searches on 23 December 2026). All code, data and the Lean proof are available at \repo.

\section{Setup}\label{sec:setup}

Write $[q]=\{0,1,\dots,q-1\}$. Let $K_{4,4}$ have sides $A=\{a_1,\dots,a_4\}$ and $B=\{b_1,\dots,b_4\}$, and fix $q=5$. A colouring is a pair $(x,y)\in[5]^4\times[5]^4$, where $x_i$ is the colour of $a_i$ and $y_k$ the colour of $b_k$. Each vertex of $A$ sees $y$ and each vertex of $B$ sees $x$. So a strategy consists of maps
\[
 f=(f_1,\dots,f_4)\colon[5]^4\to[5]^4,\qquad g_k\colon[5]^4\to[5]\quad(k=1,\dots,4),
\]
where $a_i$ guesses $f_i(y)$ and $b_k$ guesses $g_k(x)$.

\begin{definition}
For $p\in[5]^4$, the \emph{box} at $p$ is $B(p)=\{x\in[5]^4: x_i\ne p_i\text{ for all }i\}$. Note that $|B(p)|=4^4=256$.
\end{definition}

If $f(y)=p$, then every vertex of $A$ guesses wrongly exactly when $x\in B(p)$, and every vertex of $B$ guesses wrongly exactly when $x\notin\bigcup_k g_k^{-1}(y_k)$. Hence:

\begin{lemma}\label{lem:reform}
The strategy $(f,g)$ wins if and only if, for every $y\in[5]^4$, the set $\bigcup_{k} g_k^{-1}(y_k)$ contains the box $B(f(y))$. In particular, some $f$ makes $(f,g)$ winning if and only if for every $y$ the set $\bigcup_k g_k^{-1}(y_k)$ contains some box.
\end{lemma}

So whether a winning strategy exists depends only on $g$. For sets $S_1,\dots,S_5\subseteq[5]^4$, let $T(S_1,\dots,S_5)$ be the set of points lying in at least two of them (repeated sets are counted separately). The \emph{multiplicity} of a point $x$ is the number of indices $c$ with $x\in S_c$.

\begin{lemma}[Counting]\label{lem:count}
$|S_1|+\dots+|S_5|\le 625+4\,|T(S_1,\dots,S_5)|$.
\end{lemma}
\begin{proof}
The left side is the sum of the multiplicities over all $625$ points. Points outside $T$ have multiplicity at most $1$, and points in $T$ have multiplicity at most $5$.
\end{proof}

\begin{lemma}[Disjointness]\label{lem:disj}
If $S_c\subseteq P_c\cup V$ for each $c$, and the sets $P_1,\dots,P_5$ are pairwise disjoint, then $T(S_1,\dots,S_5)\subseteq V$.
\end{lemma}
\begin{proof}
A point outside $V$ lies in at most one $P_c$, so in at most one $S_c$.
\end{proof}

\section{Peeling}\label{sec:peel}

\begin{definition}
An \emph{$M$-set} is a set of the form $M(r)=T(B(r_1),\dots,B(r_5))$ for some $r=(r_1,\dots,r_5)\in([5]^4)^5$. An \emph{$L_2$-set} is a set of the form $T(M_1,\dots,M_5)$ with each $M_c$ an $M$-set, and an \emph{$L_3$-set} is a set of the form $T(L_1,\dots,L_5)$ with each $L_c$ an $L_2$-set.
\end{definition}

\begin{proposition}\label{prop:peel}
If a $5$-colour strategy wins on $K_{4,4}$, then $[5]^4$ contains five pairwise disjoint sets, each containing an $L_3$-set.
\end{proposition}
\begin{proof}
Let $g$ be as in Lemma~\ref{lem:reform}. Since $T$ is monotone in each argument, it is enough to find each set in the chain inside the next.

\emph{Level 1.} Fix $y_2,y_3,y_4$ and let $V=\bigcup_{k\ge2}g_k^{-1}(y_k)$. For each value $c$ of $y_1$, Lemma~\ref{lem:reform} gives a box $B(p^c)\subseteq g_1^{-1}(c)\cup V$. The fibres $g_1^{-1}(c)$ are pairwise disjoint, so by Lemma~\ref{lem:disj} the $M$-set $T(B(p^0),\dots,B(p^4))$ lies in $V$.

\emph{Level 2.} Fix $y_3,y_4$ and let $W=g_3^{-1}(y_3)\cup g_4^{-1}(y_4)$. For each value $c$ of $y_2$, level~1 gives an $M$-set $M_c\subseteq g_2^{-1}(c)\cup W$, so by Lemma~\ref{lem:disj} the $L_2$-set $T(M_0,\dots,M_4)$ lies in $W$.

\emph{Level 3.} Fix $y_4$. For each value $c$ of $y_3$, level~2 gives an $L_2$-set inside $g_3^{-1}(c)\cup g_4^{-1}(y_4)$, so an $L_3$-set lies in $g_4^{-1}(y_4)$.

The five fibres of $g_4$ are pairwise disjoint and each contains an $L_3$-set.
\end{proof}

Theorem~\ref{thm:main} (upper half) therefore follows from:

\begin{theorem}\label{thm:L3}
Every $L_3$-set has at least $126$ points.
\end{theorem}

Indeed, five disjoint sets of at least $126$ points would need $630>625$ points. The rest of the upper bound proves Theorem~\ref{thm:L3}.

\section{Bounding \texorpdfstring{$L_2$}{L2}- and \texorpdfstring{$L_3$}{L3}-sets}\label{sec:levels}

For a set $S\subseteq[5]^4$, define its \emph{box deficiency}
\[
 d(S)=256-\max_{p}|S\cap B(p)|.
\]
For $r\in([5]^4)^5$ and $0\le j\le 5$, let $n_j(r)$ be the number of points lying in exactly $j$ of the boxes $B(r_1),\dots,B(r_5)$, and write $n(r)=(n_0(r),\dots,n_5(r))$. For a profile $n$ and an integer $D\ge0$, let $\rem(n,D)$ be the largest value of $\sum_{j\ge2}k_j$ subject to $0\le k_j\le n_j$ and $\sum_{j\ge 2}(j-1)k_j\le D$. It is attained by choosing points greedily in increasing order of $j$.

\begin{lemma}\label{lem:A}
Let $r\in([5]^4)^5$, and let $S_1,\dots,S_5$ be sets with $S_b\supseteq B(r_b)\setminus E_b$, where $\sum_b|E_b|=D$. Then $T(S_1,\dots,S_5)\supseteq M(r)\setminus R$ for a set $R$ with $|R|\le\rem(n(r),D)$. Consequently
\[
 |T(S)|\ge|M(r)|-\rem(n(r),D)\quad\text{and}\quad d(T(S))\le d(M(r))+\rem(n(r),D).
\]
\end{lemma}
\begin{proof}
A point of $M(r)$ lying in exactly $j\ge2$ of the boxes lies in at least $j-e$ of the $S_b$, where $e$ is the number of $E_b$ containing it. It can leave $T$ only if $e\ge j-1$, so removing it uses at least $j-1$ of the total budget $D$. This gives the first bound. For the second, apply the first inside a box $B(w)$ attaining $d(M(r))$.
\end{proof}

\subsection*{Level 1} Directly from the table of Section~\ref{sec:data}, every $M$-set has $|M|\ge 255$ and $d(M)\le 34$. Let $\sigma(d)$ denote the least size of an $M$-set of deficiency $d$.

\subsection*{Level 2} Let $L=T(M_1,\dots,M_5)$ be an $L_2$-set. For each $b$, choose $r_b$ with $|M_b\cap B(r_b)|=256-d(M_b)$, so that $M_b\supseteq B(r_b)\setminus E_b$ with $|E_b|=d(M_b)$, and let $D=\sum_b d(M_b)$. Lemma~\ref{lem:A} and Lemma~\ref{lem:count} give
\[
 |L|\ge\max\Bigl(|M(r)|-\rem(n(r),D),\ \Bigl\lceil\tfrac{\sum_b\sigma(d(M_b))-625}{4}\Bigr\rceil\Bigr),\qquad d(L)\le d(M(r))+\rem(n(r),D).
\]
Running over all configurations $r$ and all deficiency vectors yields a finite list $\Lambda_2$ of pairs $(a,\delta)$ such that every $L_2$-set $L$ satisfies $|L|\ge a$ and $d(L)\le\delta$ for some $(a,\delta)\in\Lambda_2$. On its own this gives only $|L|\ge219$.

\subsection*{Level 3} Let $L=T(L_1,\dots,L_5)$ be an $L_3$-set, with $(a_c,\delta_c)\in\Lambda_2$ the pair covering $L_c$. Applying Lemma~\ref{lem:A} to the $L_c$ with their own best boxes $s=(s_1,\dots,s_5)$, and Lemma~\ref{lem:count}, gives
\[
 |L|\ge\max\Bigl(\min_{s}\bigl(|M(s)|-\rem(n(s),\textstyle\sum_c\delta_c)\bigr),\ \Bigl\lceil\tfrac{\sum_c a_c-625}{4}\Bigr\rceil\Bigr).
\]
Minimising over all choices of five pairs from $\Lambda_2$ gives $|L|\ge126$, which proves Theorem~\ref{thm:L3}. In the worst case the total deficiency is $288$ and the total size is $1128$, where both bounds equal $126$.

\begin{remark}
The point of tracking deficiencies is this: an $L_2$-set can only be small (near $219$ points) if it lost many points, and losing points also pushes it away from every box. At level~3 the counting bound and the box bound then cannot both be weak at once. When level~2 tracks only sizes, the same argument gives only $117.5$.
\end{remark}

\section{The finite data}\label{sec:data}

The only computed input is a table of all configurations $r$ of five boxes in $[5]^4$, listing for each one the profile $n(r)$, the size $|M(r)|$ and the deficiency $d(M(r))$. Relabelling the colours in one coordinate maps boxes to boxes, so it is enough to take each coordinate column $(r_{1,i},\dots,r_{5,i})$ to be a restricted growth string; there are $52$ of these. This gives $52^4=7{,}311{,}616$ configurations and $4123$ distinct rows.

\begin{itemize}
\item \texttt{certificate/enum.c} enumerates every ordered $4$-tuple of columns, with no further symmetry reduction, and writes the table \texttt{rows.txt} (SHA-256 \texttt{b898e7fb\ldots5bfdca}). It runs in about $30$ seconds.
\item Three separately written \texttt{numpy} enumerations in \texttt{scripts/}, which also use permutations of the coordinates, produce exactly the same profiles, (size, deficiency) pairs and rows.
\item \texttt{certificate/verify\_q5.py} reads only \texttt{rows.txt}. It recomputes level~1 (least $|M|=255$, largest $d(M)=34$), the list $\Lambda_2$ and the level~3 minimum, and asserts $5\cdot126>625$.
\item \texttt{certificate/spot.py} tests the level~2 bound on $3000$ random and clustered configurations, with no violations. In these tests the smallest $L_2$-set found had $256$ points.
\end{itemize}

\section{A winning strategy with four colours}\label{sec:win}

Identify the colours $[4]$ with $\mathbb{F}_2^2$, so that $c\oplus a$ denotes bitwise exclusive or.

\begin{theorem}\label{thm:win}
There is a winning strategy for $K_{4,4}$ with $4$ colours. Moreover, it can be chosen equivariant under translation of all colours by $\mathbb{F}_2^2$: if every hat colour $c$ is replaced by $c\oplus a$, every guess changes from $h$ to $h\oplus a$.
\end{theorem}

The strategy is given as eight tables of $256$ guesses each, one for each colouring of a vertex's four neighbours, in \texttt{q4/win\_strategy\_K44\_q4.json}. On each of the $4^8=65{,}536$ colourings at least one vertex guesses correctly; the number of correct guesses per colouring ranges from $1$ to $5$.

It was found by a SAT search restricted to equivariant strategies (\texttt{q4/symsearch.py} with arguments \mbox{\texttt{4 4 4 -{}-gens xor1,xor2}}). Equivariance reduces the unknowns to one guess per orbit of views, giving $2048$ Boolean variables, and CaDiCaL~\cite{CaDiCaL} solves the instance in minutes. Without the symmetry, the full SAT instance and a local search both found nothing in about $30$ minutes each. With other symmetry groups, such as rotating the vertices within a side or swapping the two sides, the instances were unsatisfiable.

The win is checked by a plain brute force over all colourings (\texttt{q4/check\_win.py}) and by a second, separately written checker (\texttt{q4/verify.py}). Neither finds a losing colouring. Since a winning strategy for $q$ colours gives one for every smaller $q$, Theorem~\ref{thm:win} gives $\HG(K_{4,4})\ge4$.

We do not yet have a human-readable description of this strategy beyond the tables and their symmetry.

\section{Formal verification}\label{sec:lean}

The directory \texttt{lean/} of the repository contains a Lean~4 proof (Lean v4.37.0-rc2, Mathlib at the commit recorded in \texttt{lake-manifest.json}). The game is defined for any simple graph $G$ on a vertex type $V$:
\begin{verbatim}
def Strategy (G : SimpleGraph V) (q : Nat) :=
  (v : V) -> (G.neighborSet v -> Fin q) -> Fin q
def Strategy.IsWinning (s : Strategy G q) : Prop :=
  forall c : V -> Fin q, exists v, s v (fun u => c u) = c v
def hatGuessingNumber (G : SimpleGraph V) : Nat :=
  sSup {q | exists s : Strategy G q, s.IsWinning}
\end{verbatim}
with \texttt{K44G := completeBipartiteGraph (Fin 4) (Fin 4)}. The main results are
\begin{verbatim}
theorem K44.no_winning_five : Not exists s : Strategy K44G 5, s.IsWinning
theorem K44.hatGuessingNumber_K44_le : hatGuessingNumber K44G <= 4
theorem K44Win.strat_wins : strat.IsWinning
theorem K44Win.hatGuessingNumber_K44 : hatGuessingNumber K44G = 4
\end{verbatim}

\subsection*{Upper bound} \texttt{K44.lean} proves by hand the peeling step, Lemma~\ref{lem:count}, Lemma~\ref{lem:A}, the deficiency and size bounds, the invariance of the table key under colour relabelling in each coordinate and under coordinate permutations, the reduction of every configuration to a canonical one, the dynamic-programming steps for levels~2 and~3, and the final count $5\cdot126=630>625$. The finite checks are in \texttt{K44Fast.lean} and \texttt{K44FastData.lean}, and \texttt{K44Checks.lean} discharges four of them by \texttt{native\_decide}: every canonical configuration ($341{,}055$ after sorting columns) has its key in the table; every column reduces to one of the $52$ canonical columns; every table row satisfies the level~2 and level~3 inequalities; and the dynamic-programming tables satisfy their step inequalities. \texttt{\#print axioms} reports \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, plus one axiom for each of the four \texttt{native\_decide} calls. So this half trusts the Lean compiler for those four computations, as well as the kernel. Once Mathlib is built, the checks take about seven minutes.

\subsection*{Lower bound} \texttt{K44Win.lean} stores the eight tables as base-$4$ numbers and proves \texttt{strat\_wins} by \texttt{decide +kernel}. This half depends only on \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\section{The graphs \texorpdfstring{$K_{3,n}$}{K(3,n)}}\label{sec:k3n}

\subsection*{Bounds} The following upper bound is standard; we include its short proof.

\begin{lemma}\label{lem:kmn-upper}
$\HG(K_{m,n})\le m+1$ for all $m,n\ge1$.
\end{lemma}

\begin{proof}
Let $q=m+2$ and fix a strategy. Let $X=\{(k,\dots,k)\in[q]^m:0\le k\le m\}$, a set of $m+1$ colourings of the side of size $m$ that differ pairwise in every coordinate. Each vertex on the other side guesses from the colours on the first side alone, so on $X$ it makes at most $m+1<q$ different guesses, and we can give it a colour that none of them matches. With these colours fixed, the $m$ vertices of the first side make fixed guesses $g_1,\dots,g_m$. Since the colourings in $X$ differ in every coordinate, guess $g_i$ is correct for at most one of them, so some colouring in $X$ makes every guess wrong.
\end{proof}

Since $\HG(K_{3,3})=3$~\cite{HIP} and the hat guessing number does not decrease when vertices or edges are added, $3\le\HG(K_{3,n})\le4$ for every $n\ge3$, and the set of $n$ with $\HG(K_{3,n})=4$ is upward closed. Gadouleau and Georgiou~\cite{GG} show that $\HG(K_{q-1,(q-1)^{q-1}})\ge q$, which for $q=4$ gives $\HG(K_{3,27})=4$.

\subsection*{A reduction} Write $x\in[4]^3$ for the colours on the side of size $3$ (the \emph{left} side) and $y\in[4]^n$ for those on the other (the \emph{right} side). A strategy consists of maps $f_j\colon[4]^3\to[4]$ for the right vertices $j=1,\dots,n$ and $g_i\colon[4]^n\to[4]$ for the left vertices $i=1,2,3$. By a \emph{box} we mean a set $A_1\times A_2\times A_3\subseteq[4]^3$ with $|A_1|=|A_2|=|A_3|=3$.

\begin{lemma}\label{lem:k3n-reduction}
Maps $f_1,\dots,f_n\colon[4]^3\to[4]$ are part of a winning strategy on $K_{3,n}$ with $4$ colours if and only if, for every $y\in[4]^n$, the set
\[U(y)=\bigcup_{j=1}^n f_j^{-1}(y_j)\]
contains a box.
\end{lemma}

\begin{proof}
Fix $y$, and let the left vertices guess $t=(g_1(y),g_2(y),g_3(y))$. Some left vertex is correct exactly when $x_i=t_i$ for some $i$, so the left vertices all fail exactly on the box $B(t)=\prod_i([4]\setminus\{t_i\})$, while some right vertex is correct exactly when $x\in U(y)$. So the strategy wins at every $(x,y)$ with this $y$ if and only if $B(t)\subseteq U(y)$. Every box is $B(t)$ for exactly one $t$, so suitable $g_i$ exist if and only if $U(y)$ contains a box for every $y$.
\end{proof}

In other words, each $f_j$ partitions $[4]^3$ into four classes, and the condition is that every choice of one class from each partition covers a box. There are $4^n$ choices to check.

\subsection*{The strategy for \texorpdfstring{$K_{3,8}$}{K(3,8)}} Table~\ref{tab:k38} gives eight maps $f_j$. Row $j$ lists $f_j(x)$ for the $64$ colourings $x=(x_1,x_2,x_3)\in\{0,1,2,3\}^3$ in increasing order of $16x_1+4x_2+x_3$.

\begin{table}[ht]
\centering\small
\begin{tabular}{rl}
$f_{1}$ & \texttt{1111000011220022110111101122002233333333112201223333333311220022} \\
$f_{2}$ & \texttt{2201131213312020223121221331202023302021133120201332131213312020} \\
$f_{3}$ & \texttt{0000000032323232111111113232323211111111323232320000000032323232} \\
$f_{4}$ & \texttt{3333222211232030333311113312101200001111311123320000222221111022} \\
$f_{5}$ & \texttt{1111000000331133110111100033113322222222003310332222222200331133} \\
$f_{6}$ & \texttt{3333111133002112000022223300211200001111330021123333222233002112} \\
$f_{7}$ & \texttt{3333222212120033111122221212003333330000121200331111000012120033} \\
$f_{8}$ & \texttt{0000000012211221333333331221122100000000122112213333333312211221} \\
\end{tabular}
\caption{The maps $f_1,\dots,f_8$ of a winning strategy on $K_{3,8}$ with $4$ colours (also in \texttt{k3n/k38\_win.json}).}\label{tab:k38}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:k38}]
For each of the $4^8=65{,}536$ choices of $y$, the set $U(y)$ for the maps of Table~\ref{tab:k38} contains a box; this is a finite check, done by computer. By Lemma~\ref{lem:k3n-reduction} the maps extend to a winning strategy with $4$ colours, in which the left vertices name the lexicographically first $t$ with $B(t)\subseteq U(y)$. So $\HG(K_{3,8})\ge4$, and Lemma~\ref{lem:kmn-upper} gives equality. Since $K_{3,8}\subseteq K_{3,n}$ for $n\ge8$, the same holds for every $n\ge8$.
\end{proof}

The check was done three ways: by counting the choices $y$ whose $U(y)$ contains no box (there are none); by building the full strategy and testing all $4^{11}=4{,}194{,}304$ colourings of $K_{3,8}$ (\texttt{k3n/verify.py}); and by writing out explicit guess tables for all eleven vertices and testing every colouring again with a separately written program (\texttt{k3n/verify2.py}). Every colouring has a correct guess. The Lean proof is described below.

\subsection*{How it was found} We searched for the maps $f_j$ by simulated annealing, minimising the number of $y\in[4]^n$ whose $U(y)$ contains no box, with moves that change one value of one $f_j$. For $n=8$, one run of about eight hours on a laptop reached $0$. A counterexample-guided SAT search, and a random search over maps that are linear over $\mathbb{F}_4$ or $\mathbb{Z}_4$, found no win for $n\in\{5,6,8,10\}$ in the time we gave them. Eight-hour annealing runs for $n=7$ and $n=6$ left $148$ of $16{,}384$ and $259$ of $4{,}096$ choices uncovered, so they found no win.

\subsection*{Formal verification} \texttt{k3n/lean/K38Win.lean} uses Lean~4 alone, without Mathlib. It states the winning property directly for $K_{3,8}$ rather than through the general definition of Section~\ref{sec:lean}:
\begin{verbatim}
theorem K38.k38_wins (x : Fin 3 -> Fin 4) (y : Fin 8 -> Fin 4) :
  (exists i, leftGuess i y = x i) \/ (exists j, rightGuess j x = y j)
\end{verbatim}
Here \texttt{rightGuess j} reads row $j$ of Table~\ref{tab:k38} and depends only on \texttt{x}, and \texttt{leftGuess i} depends only on \texttt{y}, so each vertex sees exactly its neighbours. The finite check is a Boolean function proved equal to \texttt{true} by \texttt{native\_decide}; the step from it to the theorem is proved by hand. \texttt{\#print axioms} reports \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound} and the axiom for that one \texttt{native\_decide} call, so this proof trusts the Lean compiler as well as the kernel. It checks in about $40$ seconds.

\section{Smaller cases}\label{sec:small}

The same tools were run on cases with known answers.
\begin{itemize}
\item The peeling chain of Sections~\ref{sec:peel}--\ref{sec:levels}, run for $(n,q)=(2,3),(3,3),(4,3)$, finds no contradiction, as it must, since these games are winnable. For $(n,q)=(3,4)$ it proves that $4$ colours lose on $K_{3,3}$. For $(n,q)=(4,4)$ the bound it gives is $0$, so it says nothing there.
\item A SAT search found winning $3$-colour strategies on $K_{2,2}$ and $K_{3,3}$, each confirmed by brute force.
\end{itemize}
Together these reproduce $\HG(K_{2,2})=\HG(K_{3,3})=3$.

For $K_{3,4}$ we have $3\le\HG(K_{3,4})\le4$, since $K_{3,3}\subseteq K_{3,4}\subseteq K_{4,4}$, and we found no published value; by Theorem~\ref{thm:k38}, the least $n$ with $\HG(K_{3,n})=4$ lies between $4$ and $8$. No $4$-colour win on $K_{3,4}$ was found. Strategies invariant under rotating and transposing each side (with or without colour negation), or under negation alone, have no win. Adding to the $\mathbb{F}_2^2$-equivariance of Theorem~\ref{thm:win} any one of rotating side $A$, rotating side $B$, swapping two vertices of $A$, swapping two vertices of $B$, both swaps, or colour negation also gives no win. The $\mathbb{F}_2^2$-equivariant search on its own, and a search over strategies equivariant under shifting colours by one, ran for about $64$ and $40$ minutes without an answer.

\section{Open problems}

\begin{itemize}
\item Determine $\HG(K_{n,n})$ for $n\ge5$, and decide Conjecture~\ref{conj:HIP} in general; it is known only for $n\in\{3,4\}$ and for large $n$~\cite{Ran}.
\item Determine the least $n$ with $\HG(K_{3,n})=4$. By Theorem~\ref{thm:k38} it is at most $8$, and it is at least $4$.
\item Give a human-readable description of a $4$-colour winning strategy on $K_{3,8}$, and a proof of Theorem~\ref{thm:k38} checked by the Lean kernel alone.
\item Find a human-readable description of a $4$-colour winning strategy on $K_{4,4}$.
\item Give a proof of the $5$-colour bound that is checked by the Lean kernel alone.
\end{itemize}

\section*{Use of AI}
The computer searches, the code, the Lean formalisation and the first draft of this paper were produced with an AI assistant, working under my direction. I chose the problems and the approaches to try, and I take responsibility for the contents. Every result here is checked by computer, and the main theorems are proved in Lean~4 (Sections~\ref{sec:lean} and~\ref{sec:k3n}). The five-colour bound and the $K_{3,8}$ win also use \texttt{native\_decide}, so they trust the Lean compiler as well as the kernel.

\section*{Data availability}
All code, data, logs and the Lean proof are released under the Apache License~2.0 at
\begin{center}\repo.\end{center} An earlier version of this note, covering $K_{4,4}$ only, is archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25324925}.


\begin{thebibliography}{9}

\bibitem{ABST}
N.~Alon, O.~Ben-Eliezer, C.~Shangguan and I.~Tamo,
\emph{The hat guessing number of graphs},
J. Combin. Theory Ser. B \textbf{144} (2020), 119--149.

\bibitem{CaDiCaL}
A.~Biere, K.~Fazekas, M.~Fleury and M.~Heisinger,
\emph{CaDiCaL, Kissat, Paracooba, Plingeling and Treengeling entering the SAT Competition 2020},
in: Proc. of SAT Competition 2020: Solver and Benchmark Descriptions, Dept. of Computer Science Report Series B \textbf{B-2020-1}, University of Helsinki, 2020, 50--53.

\bibitem{BHKL}
S.~Butler, M.~T.~Hajiaghayi, R.~D.~Kleinberg and T.~Leighton,
\emph{Hat guessing games},
SIAM J. Discrete Math. \textbf{22} (2008), 592--605.

\bibitem{GG}
M.~Gadouleau and N.~Georgiou,
\emph{New constructions and bounds for Winkler's hat game},
SIAM J. Discrete Math. \textbf{29} (2015), 823--834. arXiv:1311.2022.

\bibitem{HIP}
X.~He, Y.~Ido and B.~Przybocki,
\emph{Hat guessing on books and windmills},
Electron. J. Combin. \textbf{29}(1) (2022), P1.12. arXiv:2010.13249.

\bibitem{Lean4}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language},
in: Automated Deduction -- CADE 28, Lecture Notes in Comput. Sci. \textbf{12699}, Springer, 2021, 625--635. doi:10.1007/978-3-030-79876-5\_37.

\bibitem{Mathlib}
The mathlib Community,
\emph{The Lean mathematical library},
in: Proc. 9th ACM SIGPLAN Int. Conf. on Certified Programs and Proofs (CPP 2020), ACM, 2020, 367--381. doi:10.1145/3372885.3373824.

\bibitem{Ran}
\v{Z}.~Ran\dj{}elovi\'c,
\emph{Sublinear bounds for hat guessing numbers on bipartite graphs and directed blow-ups},
arXiv:2611.38352 (2026).

\end{thebibliography}
\end{document}